\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=24mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 67: A Short, Lean-Verified Proof by Dilation and Entropy},pdfauthor={C. M. Hong}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\law}{\mathcal L}
\newcommand{\HH}{\mathsf H}
\newcommand{\I}{\mathsf I}

\title[Erd\H{o}s Problem 67: Dilation and Entropy]{Erd\H{o}s Problem 67:\\ A Short, Lean-Verified Proof by Dilation and Entropy}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/8a178386ffc0f5fef0b77738bb5449d50efeea95}{Mathlib v4.29.0}}
\IfFileExists{Erdos_67_Lean_Zenodo.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Erdos_67_Lean_Zenodo.zip} >>} file {Erdos_67_Lean_Zenodo.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Erdos_67_Lean_Zenodo.zip) /UF (Erdos_67_Lean_Zenodo.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Erdos_67_Lean_Zenodo.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{\texttt{Erdos\_67\_Lean\_Zenodo.zip} (attached to this PDF)}%
}{\newcommand{\leanarchive}{\texttt{Erdos\_67\_Lean\_Zenodo.zip}}}
\newcommand{\paperdoi}{\href{https://doi.org/10.5281/zenodo.25645827}{doi:10.5281/zenodo.25645827}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of Erd\H{o}s Problem 67 that is significantly shorter than the original proof by Tao. We prove that every sequence of unit vectors in a real or complex Hilbert space has unbounded sums along homogeneous arithmetic progressions. We avoid the logarithmically averaged Elliott theorem by applying an entropy estimate to a single pair of sites in a stationary process with an exact scaling law. Appendix~A gives elementary replacements for the theorems of Dirichlet and Vinogradov. For random dilates and translates, we prove the sharp lower bound $(4/(9\log 3)-o(1))\log H$ for the limiting mean square of block sums averaged over lengths up to $H$. We characterize equality. The sampling limit precedes $H\to\infty$, so this gives no rate in the sequence length. Lean verifies the results by a variant of the proof.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{8pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 1pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\section{The discrepancy problem}
Given unit vectors $u_1,u_2,\ldots$ in a real or complex Hilbert space, write
\[
 S_d(m)=\sum_{j=1}^{m}u_{dj},\qquad S_d(0)=0.
\]
The case of signs is Erd\H{o}s Problem 67. We prove the following form of Tao's theorem.
\begin{theorem}[Tao {\cite[Theorem 1.1]{T}}]\label{th:tao}
For every such sequence, $\sup_{d,m\ge1}\|S_d(m)\|=\infty$.
\end{theorem}

The starting point is a difference of two prefixes. If all the prefixes have norm at most $C$, then
\[
 \left\|\sum_{j=0}^{h-1}u_{d(n+j)}\right\|
 =\|S_d(n+h-1)-S_d(n-1)\|\le 2C
\]
for every $d,n,h\ge1$. We choose $n$ and $d$ at random. A shift of $n$ by one preserves the limiting law. If $n$ is divisible by $r$, the identity $d(n+rj)=(rd)(n/r+j)$ transfers the factor $r$ to the step. We choose the two distributions so that this operation also preserves the law in the limit. Together these symmetries force the mean squares of the blocks to grow.

\subhead{Relation to earlier proofs.}
Tao \cite{T} uses the Polymath5 reduction to random completely multiplicative functions and the logarithmically averaged Elliott theorem \cite{E}. We apply the entropy decrement of \cite{E,TT} directly to the dilated sequence. The statistic selects a single pair of sites from each block. Its absolute value stays bounded as the prime varies, which gives a summable estimate for changes of correlation.

For every sequence of $N$ signs, Korsky \cite[Theorem 1.1]{K} finds a homogeneous progression with absolute sum at least $c\log\log N$ for all sufficiently large $N$. Three steps here have quantitative precedents in his argument. Lemma 2.1 of \cite{K} approximates averaged correlations using a signed combination of Haar measure and uniform measures on reduced fractions. His (7) gives $rw_r\le krw_{kr}+O(R^{-14})$ for $r\ge2$, $kr\le R$ and all prime factors of $k$ dividing $r$. His Lemma 4.1 concentrates the mass on prime powers.

Korsky uses Pilatte's decoupling inequality and the Siegel--Walfisz theorem. Our proof combines exact conditional scaling with a bounded single-pair entropy estimate to bypass the logarithmically averaged Elliott theorem for Hilbert-space vectors. The same argument yields the sharp constant and equality case for the iterated mean square. Section~\ref{sec:disc} proves unboundedness. Sections~\ref{sec:opt}--7 establish sharpness.

\newpage
\section{Random dilations and conditional scaling}\label{sec:process}
Let $p_i$ be the $i$th prime. For each $M\ge1$, choose $e_1,\ldots,e_M$ independently and uniformly from $\{0,\ldots,M-1\}$, and choose $n_M$ independently of them. Put
\[
 D_M=\prod_{i=1}^M p_i^{e_i},\qquad
 \PP(n_M=t)=\frac1{t\,J_M}\quad (1\le t\le M),\qquad J_M=\sum_{s=1}^M\frac1s .
\]
For $h\ge1$ set
\begin{equation}\label{eq:blocks}
 V_M(h)=\E\left\|\sum_{j=0}^{h-1}u_{D_M(n_M+j)}\right\|^2,\qquad
 V(h)=\lim_{i\to\infty}V_{M_i}(h).
\end{equation}
Fix any common subsequence $M_i\to\infty$ for which the limits exist. Such a subsequence exists by diagonal selection since $0\le V_M(h)\le h^2$.

\subhead{A scalar process.}
For signs take $Y_m=u_m$. Otherwise use a centred real Gaussian family, independent of $D_M,n_M$, with $\E Y_mY_l=\operatorname{Re}\langle u_m,u_l\rangle$. To construct it, expand the vectors in an orthonormal basis of their closed real span with the real part of the inner product. Replace the basis vectors by independent standard normal variables and sum in $L^2$. In both cases $\E|\sum a_mY_m|^2=\|\sum a_m u_m\|^2$ for finitely supported real coefficients.

Pass to a further subsequence along which the joint laws of
\[
 X_j^{(M)}=Y_{D_M(n_M+j)}\quad(j\ge0),\qquad R_d^{(M)}=n_M\bmod d\quad(d\ge1)
\]
converge on all finite sets of coordinates. Tightness follows from the uniform second moments and the finite residue spaces. Diagonal selection gives consistent laws, defining a process $(X_j,R_d)$. The fourth moments of the scalar coordinates are at most three. Hence products of two coordinates are uniformly integrable and second moments pass to the limit. In particular
\[
 \E X_0^2=1,\qquad V(h)=\E\left|\sum_{j<h}X_j\right|^2,
\]
where sums over $j<h$ start at zero.

\subhead{Shift and scaling.}
Shifting $n_M$ by one costs exactly $1/J_M$ in total variation, by telescoping the decreasing weights and including both endpoints. The limit law is therefore invariant under $X_j\mapsto X_{j+1}$, $R_d\mapsto R_d+1\bmod d$. This makes $R_d$ uniform. Compatibility of the residues passes to the limit, so the Chinese remainder theorem makes the $R_p$ independent over primes.

For each fixed $d$, the crucial second symmetry is
\begin{equation}\label{eq:scaling}
 \law\big((X_{dj})_{j\ge0}\mid R_d=0\big)=\law\big((X_j)_{j\ge0}\big).
\end{equation}
Indeed, given $d\mid n_M$, write $n_M=dt$. The harmonic law of $t$ stops at $\lfloor M/d\rfloor$, at distance $1-J_{\lfloor M/d\rfloor}/J_M=o(1)$ from the original law. The indices become $(dD_M)(t+j)$. Once the first $M$ primes contain every prime factor of $d$, multiplying $D_M$ by $d$ translates the exponent box by $v_p(d)$ in each such coordinate. The proportion lost at its boundary is at most
\[
 1-\prod_{p\mid d}\left(1-\frac{v_p(d)}M\right)
 \le \frac1M\sum_{p\mid d}v_p(d)
 \qquad(M\ge d).
\]
Thus the two independent laws change by $o(1)$ in total variation. Conditioning passes to the limit since the residue is discrete and the event has limiting probability $1/d>0$.

\newpage
\section{The spectrum and a prime correlation estimate}
Put $e(t)=\exp(2\pi it)$ on $\T=\R/\Z$. Write $\lambda$ for normalised Lebesgue measure and $\sigma_q$ for the uniform probability measure on points of exact denominator $q$, with $\sigma_1=\delta_0$. Extend $c(h)=\E X_0X_h$ evenly to $\Z$.

\begin{theorem}[Two-point spectral measure]\label{th:structure}
For the process in Section~\ref{sec:process}, the probability measure $\mu$ with $\widehat\mu(h)=\int e(hx)\,\dd\mu(x)=c(h)$ has the form
\begin{equation}\label{eq:mix}
 \mu=\alpha\lambda+\sum_{q\ge1}w_q\sigma_q,\qquad
 \alpha,w_q\ge0,\qquad \alpha+\sum_{q\ge1}w_q=1.
\end{equation}
Whenever every prime factor of $d$ divides $q$, one has $w_{qd}\ge w_q/d$.
\end{theorem}

The measure exists because $L^{-1}\E|\sum_{j<L}X_j e(jx)|^2\,\dd x$ has mass one and $h$th coefficient $(1-|h|/L)_+c(h)$. Weak compactness gives a limit, unique by trigonometric approximation. Expanding a square gives
\begin{equation}\label{eq:energy}
 V(h)=\int_{\T}|G_h(x)|^2\,\dd\mu(x),\qquad G_h(x)=\sum_{j<h}e(jx).
\end{equation}

\begin{lemma}\label{lem:entropy}
For each $h\ge1$ and $\epsilon>0$, $\displaystyle\sum_{p:\,|c(ph)-c(h)|>\epsilon}1/p<\infty$, where $p$ runs over primes.
\end{lemma}
\begin{proof}
First take a finite-valued $Z_j=f(X_j)$ with $|Z_j|\le B$, and put $a(t)=\E Z_0Z_t$. For $k\ge0$ set $L_k=(h+1)2^{k+1}$, $W_k=(Z_j)_{j<L_k}$ and $U_k=(R_p)_{p<2^k}$. If $2^k\le p<2^{k+1}$, use the unique $0\le i<p$ with $i\equiv-R_p\bmod p$ and put
\[
 F_p(W_k,R_p)=Z_iZ_{i+ph}.
\]
Both sites lie in the block since $i+ph<(h+1)p<L_k$. Shifting by $r$ sends the condition $R_p=-r$ to $R_p=0$. Thus stationarity and \eqref{eq:scaling} give
\[
 \E F_p=\sum_{r=0}^{p-1}\E[\ind_{\{R_p=-r\}}Z_rZ_{r+ph}]
 =p\,\E[\ind_{\{R_p=0\}}Z_0Z_{ph}]=a(h).
\]
Let $P$ be the joint law of $(W_k,R_p)$ and $Q$ the product of its marginals. Under $Q$ each fixed pair has expectation $a(ph)$, and the choice of the pair is independent of the block. Since $|F_p|\le B^2$, Pinsker's inequality gives
\[
 |a(h)-a(ph)|^2\le4B^4 d_{\rm TV}(P,Q)^2\le 2B^4\I(W_k;R_p),
\]
where $\I$ denotes mutual information computed with natural logarithms.

Write $b_k=\HH(W_k\mid U_k)/L_k$ for the conditional Shannon entropy per site. The chain rule and subadditivity give
\[
 \sum_{2^k\le p<2^{k+1}}\I(W_k;R_p)
 \le\HH(W_k\mid U_k)-\HH(W_k\mid U_{k+1})\le L_k(b_k-b_{k+1}).
\]
Indeed, revealing earlier residues leaves the entropy of the next residue unchanged by independence, and can only reduce it given $W_k$. For the second inequality, split $W_{k+1}$ in half. Both halves have the same entropy given $U_{k+1}$ because shifting permutes the conditioning values. Consequently $\HH(W_{k+1}\mid U_{k+1})\le2\HH(W_k\mid U_{k+1})$.

Using $1/p\le2^{-k}$ and telescoping gives $\sum_p |a(ph)-a(h)|^2/p\le4B^4(h+1)b_0$. Finally, if $\|X_0-Z_0\|_2\le\delta$, Cauchy--Schwarz gives $|c(t)-a(t)|\le\delta(2+\delta)$ uniformly in $t$. Choose a finite approximation with this error below $\epsilon/4$ and apply the bound with threshold $\epsilon/2$.
\end{proof}

\newpage
\section{Proof of the spectral description}\label{sec:identify}
\subhead{Lifting an atom.}
The spectral measure of $(X_{dj})_{j\ge0}$ is the image $(T_d)_*\mu$ under $T_d x=dx$, since its $h$th coefficient is $c(dh)$. For a fixed $t$,
\[
 \E\left|\frac1L\sum_{j<L}X_j e(-jt)\right|^2
 =\int_{\T}\left|\frac{G_L(x-t)}{L}\right|^2\dd\mu(x)\longrightarrow\mu\{t\}.
\]
The integrand is bounded by one and tends to $\ind_{\{t\}}(x)$. By \eqref{eq:scaling} the same expectation is obtained by replacing $X_j$ with $X_{dj}$ and conditioning on $R_d=0$. Dropping that condition costs at most $d$ for a nonnegative variable. Taking limits gives
\begin{equation}\label{eq:lift}
 \mu\{t\}\le d\,(T_d)_*\mu\{t\}=d\sum_{dx=t}\mu\{x\}.
\end{equation}
If $t$ is irrational the preimage sets are disjoint for distinct $d$, since $dx=d'x$ would make $x$ rational. Summation of $\mu\{t\}/d$ forces $\mu\{t\}=0$. For $t=a/q$ in lowest terms the preimages are $(a+jq)/(qd)$, $0\le j<d$. If each prime dividing $d$ divides $q$, all these fractions are reduced. Summing \eqref{eq:lift} over the points of denominator $q$ proves $w_{qd}\ge w_q/d$ for their total masses. This is the limiting counterpart of Korsky's inequality \cite[(7)]{K}.

\subhead{Uniformity.}
Fix $q>1$ and a unit $u$ modulo $q$. By Dirichlet's theorem \cite{D}, the primes in this class have divergent reciprocal sum. For each $i$ choose a prime $\ell_i$ in the class, larger than the previous one, with $|c(\ell_i h)-c(h)|\le1/i$ for $1\le h\le i$. Lemma~\ref{lem:entropy} excludes only a finite union of sets of finite reciprocal sum. Thus $\widehat{(T_{\ell_i})_*\mu}(h)=c(\ell_i h)\to c(h)$ for each integer $h$. Approximating continuous functions by trigonometric polynomials gives $(T_{\ell_i})_*\mu\Rightarrow\mu$. For any point $t$ of denominator $q$ we have $\ell_i t=ut$. Applying the closed-set inequality for weak convergence to $\{ut\}$ gives
\[
 \mu\{ut\}\ge\limsup_i (T_{\ell_i})_*\mu\{ut\}\ge\mu\{t\}.
\]
Since multiplication by $u$ permutes a finite set, equality holds on each cycle. The unit group acts transitively, proving uniformity.

\subhead{The continuous part.}
Write $\mu_r=\sum_{q\ge1}w_q\sigma_q$ and $\nu=\mu-\mu_r$. For fixed $h\ne0$, $\widehat\mu_r(ph)\to\widehat\mu_r(h)$ as $p\to\infty$, since primes eventually permute each fixed level and the tail mass tends to zero. Lemma~\ref{lem:entropy} therefore gives
\begin{equation}\label{eq:weighted}
 \frac{\sum_{p\le X}\widehat\nu(ph)/p}{\sum_{p\le X}1/p}\longrightarrow\widehat\nu(h).
\end{equation}
Indeed, outside a set of finite reciprocal sum the error is arbitrarily small, and the coefficients are bounded. On the other hand, Vinogradov's theorem \cite{V} gives $\pi(X)^{-1}\sum_{p\le X} e(phx)\to0$ for irrational $x$, where $\pi(X)$ counts primes up to $X$. The atomless measure $\nu$ gives zero mass to rational points. Dominated convergence yields $A(X)=\sum_{p\le X}\widehat\nu(ph)=o(\pi(X))$.

Partial summation preserves this zero limit. In fact
\[
 \sum_{p\le X}\frac{\widehat\nu(ph)}p
 =\frac{A(X)}X+\int_2^X\frac{A(t)}{t^2}\,\dd t,\qquad
 \sum_{p\le X}\frac1p=\frac{\pi(X)}X+\int_2^X\frac{\pi(t)}{t^2}\,\dd t.
\]
For $t\ge T_\epsilon$ use $|A(t)|\le\epsilon\pi(t)$. The earlier integral is bounded independently of $X$, so division by the divergent second sum gives a limiting upper bound of $\epsilon$ in absolute value. By \eqref{eq:weighted}, $\widehat\nu(h)=0$. Uniqueness gives $\nu=\nu(\T)\lambda$. This proves Theorem~\ref{th:structure}.\hfill$\square$

\newpage
\subhead{Related spectral results.}
Frantzikinakis and Host \cite[Theorem 1.5]{FH} exclude irrational eigenvalues in joint logarithmic Furstenberg systems of bounded multiplicative functions. Frantzikinakis, Lema\'nczyk and de la Rue \cite[Corollary 2.2(i)]{FLR} prove divisibility of the eigenvalue set for logarithmic systems of nonvanishing completely multiplicative functions. Their Theorem 2.4 relates trivial rational spectrum to strong stationarity in the logarithmic setting. Here the input sequence is arbitrary. Theorem~\ref{th:structure} concerns the spectral measure of a single coordinate, and \eqref{eq:lift} controls the amount of mass carried by the preimages of an atom.

\section{Unbounded discrepancy}\label{sec:disc}
The mass at a denominator can decrease as we pass to its multiples. The mean square at those multiples grows fast enough to compensate. To see this, for $q>1$ put
\[
 B_H(q)=\frac1H\sum_{h=1}^H\int |G_h|^2\,\dd\sigma_q.
\]
Since $G_q(x)=0$ on the support of $\sigma_q$, the integrals are periodic in $h$ with period $q$. We claim
\begin{equation}\label{eq:period}
 B_q(q)=\frac{q}{6}\prod_{p\mid q}(1+1/p),\qquad
 |B_H(q)-B_q(q)|\le\frac qH B_q(q).
\end{equation}
For $1\le h\le q$ orthogonality gives
\[
 \sum_{a=0}^{q-1}|G_h(a/q)|^2
 =\sum_{0\le i,j<h}\sum_{a=0}^{q-1}e((i-j)a/q)=qh.
\]
Removing $a=0$ subtracts $h^2$. Averaging over $h$ gives $q^{-1}\sum_{h=1}^q h(q-h)=(q^2-1)/6$. Each divisor $r$ of $q$ contributes a whole number of periods, so grouping by reduced denominator gives
\[
 \sum_{\substack{r\mid q\\r>1}}\varphi(r)B_r(r)=\frac{q^2-1}6.
\]
M\"obius inversion gives $6\varphi(q)B_q(q)=q^2\prod_{p\mid q}(1-p^{-2})$, as claimed. A final incomplete period contributes between zero and a full period, proving the error bound.

\begin{proof}[Proof of Theorem~\ref{th:tao}]
Equations \eqref{eq:mix} and \eqref{eq:energy} give
\begin{equation}\label{eq:decomp}
 \mathcal V(H):=\frac1H\sum_{h=1}^H V(h)
 =\alpha\frac{H+1}{2}+w_1\frac{(H+1)(2H+1)}6+\sum_{q>1}w_q B_H(q).
\end{equation}
The first two terms use $\int|G_h|^2\,\dd\lambda=h$ and $|G_h(0)|^2=h^2$. If $\alpha>0$ or $w_1>0$, the mean therefore tends to infinity.

Otherwise choose $q>1$ with $w_q>0$. For each $j\ge0$ with $q^{j+1}\le H/2$, Theorem~\ref{th:structure} and \eqref{eq:period} give
\[
 w_{q^{j+1}}B_H(q^{j+1})\ge
 \frac{w_q}{q^j}\cdot\frac12\cdot\frac{q^{j+1}}6=\frac{qw_q}{12}.
\]
The number of these levels tends to infinity. Thus $\mathcal V(H)\to\infty$ in every case. A uniform prefix bound $C$ would give $V_M(h)\le4C^2$ for all $M,h$ and hence $\mathcal V(H)\le4C^2$, a contradiction.
\end{proof}

\newpage
\section{The sharp constant for the iterated mean square}\label{sec:opt}
\begin{theorem}\label{th:sharp}
For every common subsequential limit in \eqref{eq:blocks}, with natural logarithms,
\begin{equation}\label{eq:sharp}
 \liminf_{H\to\infty}\frac{\mathcal V(H)}{\log H}\ge\frac4{9\log 3}.
\end{equation}
Equality holds precisely when $\mu=\sum_{k\ge1}(2/3^k)\sigma_{3^k}$. A sequence of signs realises this law.
\end{theorem}
The proof of Theorem~\ref{th:tao} did not use parity. To obtain the sharp constant we also need the following parity argument.

\subhead{Excluding denominator two.}
Suppose $w_1=0$. Let $E_L,O_L$ be the averages of $X_{2j},X_{2j+1}$ respectively over $0\le j<L$. The full average $(E_L+O_L)/2$ tends to zero in $L^2$ by the atom formula at zero. This also holds conditionally on $R_2=0$, where \eqref{eq:scaling} gives $E_L\to0$ in $L^2$. Hence $O_L\to0$ there as well. Shifting the process forward by one takes $R_2=0$ to $R_2=1$ and makes the old odd sites the new even sites. Thus $E_L$ tends to zero on both residue classes. Its unconditional limiting second moment is $(T_2)_*\mu\{0\}=w_1+w_2$, proving $w_2=0$.

\begin{proof}[Proof of the bound]
We may assume the lower limit is finite, so \eqref{eq:decomp} gives $\alpha=w_1=0$, and the preceding argument gives $w_2=0$. Following the two-prime argument of \cite[Lemma 4.1]{K}, suppose $w_q>0$ and distinct primes $p,r$ divide $q$. Use all $qp^i r^j$ with $0\le i\le\log H/(4\log p)$ and $0\le j\le\log H/(4\log r)$. These are distinct and at most $q\sqrt H\le H/2$ for large $H$. Each contributes at least $qw_q/12$, giving growth of order at least $(\log H)^2$. Thus only prime powers remain.

Fix a prime $p$. Let $k_0=1$ for odd $p$ and $k_0=2$ for $p=2$. Put $m_p=\sum_{k\ge k_0}w_{p^k}$. The numbers $a_k=p^kw_{p^k}$ are nondecreasing by Theorem~\ref{th:structure}. Let $A_p=\lim_k a_k$, possibly infinite. Summing $w_{p^k}\le A_p p^{-k}$ gives
\[
 A_p\ge(p-1)p^{k_0-1}m_p.
\]
Set $K=\lfloor\log(H/\log H)/\log p\rfloor$, so $p^k/H\le1/\log H$ for $k\le K$. By \eqref{eq:period}, the contribution from $p$ divided by $\log H$ is at least
\[
 \left(1-\frac1{\log H}\right)\frac{1+1/p}{6}\,
 \frac{K-k_0+1}{\log H}\,
 \frac{\sum_{k=k_0}^{K}a_k}{K-k_0+1}.
\]
The last factor tends to $A_p$ by Ces\`aro averaging, also for an infinite limit, and the preceding ratio tends to $1/\log p$. The resulting lower bound is
\[
 \frac{1+1/p}{6\log p}A_p\ge C_pm_p,\qquad C_p=\frac{p^{k_0-1}(p-p^{-1})}{6\log p}.
\]
The exclusion of denominator two matters here. With $k_0=1$ the coefficient for $p=2$ would be $1/(4\log2)$, smaller than $4/(9\log3)$.

For odd primes $C_p=\sinh(\log p)/(3\log p)$ increases strictly by the power series. Also $C_2=1/(2\log2)>C_3=4/(9\log3)$. Summing first over finite sets of primes and then using $\sum_p m_p=1$ proves \eqref{eq:sharp}.
\end{proof}

\newpage
\subhead{Equality in the bound.}
If equality holds in \eqref{eq:sharp}, the strict minimum at $3$ forces $m_3=1$. The bound involving $A_3$ then gives $A_3\le2$, while the geometric majorant gives $A_3\ge2$. Thus $w_{3^k}\le 2/3^k$ for all $k\ge1$. Since $\sum_{k\ge1}2/3^k=1$, each inequality is an equality.

Conversely, assume these weights and take $K=\lfloor\log H/\log3\rfloor$. Each $k\le K$ contributes $4/9+O(3^k/H)$ by \eqref{eq:period}. The errors sum to $O(1)$. For $k>K$ and $h\le H$ summing $|G_h(a/3^k)|^2$ over all residues $a$ gives $3^kh$, so the mean over primitive roots is at most $3h/2$. Since $\sum_{k>K}2/3^k=3^{-K}$, the tail contributes $O(1)$. Hence
\[
 \mathcal V(H)=\frac4{9\log3}\log H+O(1).
\]
When $H=3^K$, each lower level completes whole periods. For $k>K$ we have $h\le 3^{k-1}$, so removing the multiples of three leaves $3^kh-3^{k-1}h=\varphi(3^k)h$. The tail at length $h$ is therefore exactly $h/H$. Averaging gives
\begin{equation}\label{eq:exact}
 \mathcal V(3^K)=\frac{4K}{9}+\frac{3^K+1}{2\cdot3^K}.
\end{equation}

\section{A ternary sequence attaining equality}
Let $\chi$ be the nonprincipal character modulo three and put $u_{3^j m}=\chi(m)$ for $3\nmid m$. This is the Borwein--Choi--Coons example with $u_3=1$ \cite[Example 1.4]{T}. Complete multiplicativity removes $D_M$ from each squared block sum. Resolve the sequence into periodic functions
\[
 u_n=\sum_{k\ge1}g_k(n),\qquad
 g_k(n)=
 \begin{cases}
 \chi(n/3^{k-1})&\text{if }3^{k-1}\mid n,\\
 0&\text{otherwise}.
 \end{cases}
\]
In a period of length $3^k$ the two nonzero values occur at $3^{k-1}$ and $2\cdot3^{k-1}$. The coefficient at $a/3^k$ is $3^{-k}(e(-a/3)-e(-2a/3))$. Its squared modulus is zero for $3\mid a$ and $3/3^{2k}$ otherwise. Thus the frequency sets are disjoint and level $k$ has mass $\varphi(3^k)3/3^{2k}=2/3^k$.

Harmonic averages of periodic functions tend to period means by uniformity of the starting residues. For each fixed shift the remainder after level $K$ has squared modulus equal to the indicator of a multiple of $3^K$ at the shifted site. Its limiting mean square is $3^{-K}$. Cauchy--Schwarz therefore passes the periodic correlation identities to the full sequence. Thus the sequence realises the asserted spectral law and attains \eqref{eq:exact}, completing the proof of Theorem~\ref{th:sharp}.\hfill$\square$

\section*{Formal verification}
ProofFleet \cite{PF} formalised the sign case in Lean following Tao's proof. Our formalisation covers unit vectors in real and complex inner product spaces and uses neither the logarithmically averaged Elliott theorem nor the Matom\"aki--Radziwi\l\l{} theorem.

The Lean sources and verification log are in \leanarchive{}, \paperdoi. In \texttt{E67}, the declarations \texttt{paper\_theorem}, \texttt{discrepancy} and \texttt{discrepancy\_complex} prove the sign and vector cases. The declarations \texttt{theorem\_2}, \texttt{lemma3\_vectors}, \texttt{theorem\_4} and \texttt{sharp\_example} give the spectral law, the prime estimate, the sharp bound with equality and the ternary example. The factor $4$ in Lemma~\ref{lem:entropy} is proved in \texttt{single\_pair\_estimate}.

Lean uses finite random sign projections and ultrafilter limits, sieves equal differences of primes directly, and follows each denominator $q\ge3$ to $qp$ for its least prime factor $p$. A recurrence over the three starting residues proves attainment. These changes preserve the sampling scheme, order of limits and theorem statements.

With Lean~4.29.0 and \mathlibversion, \texttt{verify.sh} checks the axiom reports and replays all 67 modules in the kernel. The proof uses no \texttt{sorry} and only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source ID \texttt{f99b3761e7358e0a}.

\clearpage
\appendix
\section{Elementary alternatives to Dirichlet and Vinogradov}\label{sec:appendix}
\subhead{Uniformity without Dirichlet's theorem.}
Fix $q>1$. Call a prime $p\nmid q$ exceptional if $\mu\{pt\}<\mu\{t\}$ for some point $t$ of denominator $q$. This depends only on $p\bmod q$. The closed-set argument in Section~\ref{sec:identify} applies to every class with divergent prime reciprocal sum. Thus the exceptional primes form a set $\mathcal P$ with $\sum_{p\in\mathcal P}1/p<\infty$. In particular $\#\{p\le X:p\in\mathcal P\}=o(X)$, by bounding the count beyond any fixed cutoff by $X$ times the corresponding reciprocal tail.

Fix a unit $a\bmod q$. Choose $y$ with $\sum_{p\in\mathcal P,\,p>y}1/p<1/2$. By the Chinese remainder theorem take a progression $A+Qk$ of positive integers congruent to $a\bmod q$ and to $1$ modulo every exceptional prime up to $y$, with $Q=q\prod_{p\in\mathcal P,\,p\le y}p$. Each larger exceptional prime excludes at most $N/p+1$ of the terms $0\le k<N$. Summing up to $A+QN$ excludes at most $N/2+o(N)$ terms. Some term therefore has no exceptional prime factor. Multiplying by its prime factors in turn gives $\mu\{at\}\ge\mu\{t\}$. Applying this to the inverse unit gives equality.

\subhead{An elementary estimate for prime pairs.}
For integers $1\le t\le X$, let $N_t$ count pairs $m,m+t$ of primes in $[1,X]$. We claim, uniformly in $t$, that
\begin{equation}\label{eq:sieve}
 N_t\ll \frac{X}{(\log X)^2}W(t),\qquad W(t)=\prod_{\ell\mid 2t}(1-1/\ell)^{-2},
 \qquad \sum_{t\le X}W(t)^2\ll X,
\end{equation}
where $\ell$ denotes a prime. Put $R=\lfloor X^{1/10}\rfloor$. For $\ell\nmid 2t$, define
\[
 f_\ell(m)=\frac{\ell}{\ell-2}\ind_{\{\ell\nmid m(m+t)\}}-1,\qquad g_\ell=\frac2{\ell-2}.
\]
The two excluded residues give the value $-1$ and the other $\ell-2$ give $2/(\ell-2)$. Thus the mean is zero and the mean square is
\[
 \frac1\ell\left(2+(\ell-2)\left(\frac2{\ell-2}\right)^2\right)=g_\ell .
\]
 Extend $f_d,g_d$ by multiplication over squarefree $d\le R$ coprime to $2t$, including $f_1=g_1=1$. Write $G=\sum_d g_d$. When both primes exceed $R$, $\sum_d f_d(m)=G$. 
Let $L=\operatorname{lcm}(d,e)$. By the Chinese remainder theorem the mean of $f_df_e$ over one period of length $L$ factors into local means. For $d\ne e$ a prime dividing just one of them gives a zero factor. For $d=e$ the product of the local means is $g_d$. Since $|f_d|\le d$, replacing an incomplete period by its mean costs $O(deL)=O((de)^2)$. Hence
\[
 \sum_{m\le X}\left|\sum_d f_d(m)\right|^2
 =\sum_{d,e}\left(X\ind_{\{d=e\}}g_d+O((de)^2)\right)
 =XG+O(R^6).
\]
At most $R$ pairs have $m\le R$. The other pairs contribute $G^2$ each, giving
\[
 N_t\le R+\frac1{G^2}\sum_{m\le X}\left|\sum_d f_d(m)\right|^2
 =R+\frac XG+O(R^6/G^2).
\]
\subhead{A lower bound for the sieve weight.}
Group pairs $a,b\le\sqrt R$ coprime to $2t$ by the product $d$ of the distinct primes dividing $ab$. Then $d\le ab\le R$. Dropping the size restrictions within a group bounds its sum of $1/(ab)$ by $g_d$, since for every $\ell\mid d$ the local weight satisfies
\[
 \sum_{\substack{i,j\ge0\\ i+j\ge1}}\ell^{-i-j}
 =(1-1/\ell)^{-2}-1=\frac{2}{\ell-2}-\frac{\ell}{(\ell-2)(\ell-1)^2}\le g_\ell .
\]
Summing over $d$ gives
\[
 G\ge\left(\sum_{\substack{a\le\sqrt R\\(a,2t)=1}}\frac1a\right)^2\gg\frac{(\log X)^2}{W(t)}.
\]
\par
For the second inequality, write $S(Y;Q)=\sum_{a\le Y,\,(a,Q)=1}1/a$. Removing multiples of a new prime $\ell\nmid Q$ gives
\[
 S(Y;Q\ell)=S(Y;Q)-\ell^{-1}S(Y/\ell;Q)\ge(1-1/\ell)S(Y;Q).
\]
Iterate over the primes dividing $2t$, starting with $S(\sqrt R;1)\gg\log X$, and square. Since $G\ge1$ and $R^6\le X^{3/5}$, this proves the first estimate in \eqref{eq:sieve}.

\subhead{The second moment.}
Expand $W(t)^2=16\prod_{\ell\mid t,\,\ell>2}(1+c_\ell)$ with $c_\ell=(1-1/\ell)^{-4}-1\ll1/\ell$. Put $c_d=\prod_{\ell\mid d}c_\ell$ for odd squarefree $d$, with $c_1=1$. Counting multiples gives
\[
 \sum_{t\le X}W(t)^2
 =16\!\!\sum_{\substack{d\le X\\ d\ {\rm odd,\ squarefree}}}\!c_d\left\lfloor\frac Xd\right\rfloor
 \le 16X\prod_{\ell>2}(1+c_\ell/\ell)\ll X,
\]
since $\sum_{\ell>2}c_\ell/\ell$ converges.

\subhead{Vanishing of the continuous coefficients.}
For $h\ne0$, expand the square, group by positive differences and use Chebyshev's lower bound $\pi(X)\gg X/\log X$. By \eqref{eq:sieve} and Cauchy--Schwarz,
\[
 \int\left|\frac1{\pi(X)}\sum_{p\le X}e(phx)\right|^2\dd\nu(x)
 \le\frac1{\pi(X)}+\frac2{\pi(X)^2}\sum_{t\le X}N_t|\widehat\nu(ht)|
 \ll\frac1{\pi(X)}+\left(\frac1X\sum_{t\le X}|\widehat\nu(ht)|^2\right)^{1/2}.
\]
To see why the last mean tends to zero, write
\[
 \frac1X\sum_{t\le X}|\widehat\nu(ht)|^2
 =\iint \frac1X\sum_{t\le X}e(ht(x-y))\,\dd\nu(x)\,\dd\nu(y).
\] The integrand is bounded by one and tends to zero except on $h(x-y)\in\Z$, a null set since each fibre is finite and $\nu$ has no atoms. Dominated convergence and another Cauchy--Schwarz inequality now give $A(X)=o(\pi(X))$. The two partial summation identities in Section~\ref{sec:identify} now apply. Chebyshev's lower bound alone ensures that $\sum_{p\le X}1/p\to\infty$.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}